\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,enumitem,microtype}
\usepackage{xcolor,fancyhdr}
\usepackage[unicode,breaklinks=true,colorlinks=true]{hyperref}
\definecolor{deep}{HTML}{173F50}
\definecolor{accent}{HTML}{00676D}
\hypersetup{linkcolor=deep,urlcolor=accent,citecolor=accent,pdfauthor={Zhonghan Wang},pdfsubject={Nonlinear heat conduction in a deterministic Hamiltonian chain}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\one}{\mathbf 1}
\newcommand{\papertitle}[2]{%
\hypersetup{pdftitle={#1}}%
\thispagestyle{plain}\noindent{\sffamily\small\bfseries\color{accent} TRANSPORT AND EQUILIBRIUM\hfill PREPRINT}\par
\vspace{5pt}\hrule\vspace{14pt}
\noindent{\LARGE\bfseries\color{deep}\raggedright #2\par}
\vspace{12pt}\noindent{\large Zhonghan Wang}\hfill{\small 3 January 2027}\par
\vspace{4pt}}

\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\ang}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\la}{\lambda}
\newcommand{\pr}{\mathbb P}
\numberwithin{equation}{section}

\begin{document}
\papertitle{Temperature-dependent heat conduction in a deterministic Hamiltonian chain}
{Temperature-dependent heat conduction in a deterministic Hamiltonian chain}
\begin{abstract}
We construct a one-dimensional deterministic chain with two complex
oscillator modes per site and prove a nonlinear heat equation on the
line and on a periodic chain of exactly $N$ sites observed for $O(N^2)$
steps. An Abel inversion prescribes the phase average of a smooth
two-mode collision. The resulting conductivity can be strictly decreasing
or nonmonotone, while the heat capacity is two. The initial oscillator
law may have correlations and only an extensive relative entropy bound
in addition to convergence of the energy profile. Independent Haar
controls are sampled once. We prove convergence in probability of the
energy in intervals and of the cumulative current through individual
bonds, uniformly on compact space--time windows, and identify space--time
local equilibrium. A finite-entropy rigidity argument classifies stationary
limits. On the ring we estimate returns of the same controls by differentiating
along expanding directions. The finite system has a smooth autonomous
Hamiltonian realization by suspension with one common clock.
\end{abstract}

\section{The heat law and the scope of the result}

Let $T$ denote temperature in units with Boltzmann's constant one.
Our macroscopic energy density is $v=2T$. With one lattice spacing and
one period as microscopic units, the equations are
\begin{equation}\label{eq:law}
 2\partial_t T=\partial_X\bigl(\kappa(T)\partial_X T\bigr),
 \qquad j=-\kappa(T)\partial_X T .
\end{equation}
The parameter that determines the law is a scalar function of the
energy of one mode. We first specify the allowed functions. The explicit
microscopic map follows in Sections~\ref{sec:abel} and~\ref{sec:model}.

\subsection{Admissible transfers}
Fix $0<p<1$ and set
\begin{equation}\label{eq:h}
 h(a)=pa+H(a)+\sum_{\nu=1}^{J_*} c_\nu\,\frac{a}{1+a/L_\nu},
 \qquad a\ge0 .
\end{equation}
Here $H$ is smooth up to zero and constant for $a\ge R_*$,
the sum is finite and possibly empty, $c_\nu\in\R$, and $L_\nu>0$.
Normalize $h(0)=0$ by subtracting a constant. Put
\begin{align}
 F_h(s,u)&=\frac{h(s+\sqrt{s^2-u})-h(s-\sqrt{s^2-u})}
                  {2\sqrt{s^2-u}},\qquad 0\le u\le s^2,\quad s\ge0,
       \label{eq:Fh}\\
 R_h(s,X)&= F_h(s,0)+X^2\int_0^1
              \frac{\partial_u F_h(s,X^2r)}{\sqrt{1-r}}\dd r,
              \qquad |X|\le s . \label{eq:Rh}
\end{align}
The value at $u=s^2$ is $h'(s)$. The letter $X$ inside a collision
denotes a real quadratic observable. Elsewhere $X$ is a macroscopic
position. Our assumption is the uniform bound
\begin{equation}\label{eq:gap}
 \sigma\le R_h(s,X)\le 1-\sigma\qquad (s\ge0,\ |X|\le s)
\end{equation}
for some $\sigma>0$. We will show that it implies the same bounds
on $h'$. Define the flux potential $G$ and conductivity by
\begin{equation}\label{eq:G}
 G(2T)=\int_0^\infty h(Ty)e^{-y}\dd y,\qquad
 \kappa(T)=2G'(2T)=\int_0^\infty y h'(Ty)e^{-y}\dd y .
\end{equation}
Thus $v_t=\partial_X^2G(v)$ and $j=-\partial_XG(v)$.
For instance $h(a)=pa+\varepsilon a/(1+a)$ with
$0<\varepsilon<\min(p,1-p)$ gives a conductivity decreasing from
$p+\varepsilon$ to $p$. Section~\ref{sec:abel} also gives an example
with equal limiting conductivities at zero and infinity and a strictly
larger conductivity at every intermediate temperature.

\subsection{Precise statement}
Write $\mathcal D=\R$ or $\T=\R/\Z$ and take the respective lattice
$\Lambda_N=\Z$ or $\Z/N\Z$. For $i\in\Lambda_N$ let
$X_i=i/N$ and $t_n=n/N^2$. The reduced state is $(b,z)$.
At each site $z_i=(z_{i1},z_{i2})\in\C^2$ has energy
$x_i=|z_{i1}|^2+|z_{i2}|^2$, and $b_i$ consists of five
two-dimensional torus coordinates. Write $\pi_b$ for product
normalized Haar measure on all these coordinates and $\gamma_T$ for
the two-mode probability with density
\[
 (\pi T)^{-2}\exp(-x_i/T)
\]
against four-dimensional Lebesgue measure in complex coordinates.
Write $\Gamma_T=\gamma_T^{\otimes\Lambda_N}$ and
$\pi_T=\pi_b\otimes\Gamma_T$, using the infinite product for local limits.
Let $\theta_i$ center a configuration at $i$, so
$(\theta_i z)_k=z_{i+k}$, with periodic extension on a ring.

Choose $T_\infty>0$ and a smooth strictly positive $T_0$,
periodic on the circle and equal to $T_\infty$ outside a compact set
on the line. In both cases the range lies in a compact subinterval of
$(0,\infty)$. Set $v_0=2T_0$. The initial law is
$\pi_b\otimes\rho_N$, where
\begin{equation}\label{eq:init}
 D(\rho_N\Vert\Gamma_{T_\infty})\le C N,\qquad
 N^{-1}\sum_{i\in\Lambda_N}x_i^0\delta_{X_i}
     \ \longrightarrow\ v_0(X)\dd X
 \quad\text{locally weakly in probability}.
\end{equation}
Here $D$ is relative entropy, on the entire lattice also in the
infinite case. On the circle the sum counts one period. Initial local
Gibbs products at $T_0(X_i)$ satisfy these assumptions by additivity
and a variance estimate. We impose no independence between sites
under $\rho_N$ and no initial second moment assumption on the energies.

\begin{theorem}\label{thm:main}
For each $h$ satisfying \eqref{eq:h}--\eqref{eq:gap}, use the map of
Section~\ref{sec:model} with fixed integer control speed $c\ge4$ and
fixed integer $m$ satisfying \eqref{eq:expansion}. Let $d_i^n$ be the
energy transferred from $i$ to $i+1$ in step $n$. Under \eqref{eq:init},
let $T$ solve \eqref{eq:law} with initial value $T_0$. For every fixed
$0<S<\infty$, the differences in \eqref{eq:density} and
\eqref{eq:current} tend to zero in probability uniformly over the
indicated cuts and all $0\le n\le\lfloor SN^2\rfloor$.
\begin{align}
 &\frac1N\sum_{i<l\le k}x_l^n-\int_{X_i}^{X_k} v(t_n,X)\dd X ,
                      \label{eq:density}\\
 &\frac1N\sum_{r=0}^{n-1}d_i^r-\int_0^{t_n}j(t,X_i)\dd t .
                      \label{eq:current}
\end{align}
On the line the cuts lie in any fixed compact macroscopic interval.
On the circle they range over all cuts and all oriented intervals of
length at most one period, using lifts in \eqref{eq:density}.
Equation~\eqref{eq:current} includes the spatial mean of the current.

For a bounded continuous function $f$ of finitely many reduced sites
and a continuous weight $\psi$ of compact space--time support in
$[0,S]\times\mathcal D$,
\begin{equation}\label{eq:local}
 \frac1{N^3}\sum_{0\le n<\lfloor SN^2\rfloor}\sum_i
 \psi(t_n,X_i) f(\theta_i(b^n,z^n))
 \ \xrightarrow{\ \pr\ }\
 \int_0^S\!\int_{\mathcal D}\psi(t,X)\,\pi_{T(t,X)}(f)\dd X\dd t .
\end{equation}
The convergence is under the joint initial law. All controls evolve
deterministically after time zero.
\end{theorem}

In \eqref{eq:local} the averaging includes time. We make no assertion
of local equilibrium at every prescribed time or for every initial
control configuration. The result concerns an isolated conductor.
The suspension uses zero-energy torus variables and a nontrivial
symplectic identification across a section. It leaves open the
corresponding problem for a chain with an ordinary anharmonic pair
potential on a Cartesian phase space.

\subsection{Related models and strategy}
Random redistribution of energy gives the classical heat conductor
of Kipnis, Marchioro and Presutti~\cite{KMP}. Canestrari, Liverani and
Olla~\cite{CLO} derive a heat equation for a deterministic system with
an external chaotic force. Two recent constructions are especially
close in their use of autonomous collision mechanisms. Misaki~\cite{Misaki}
reports normal conduction in dimensions one and two, with heat capacity
two, conductivity matrix $I_d/2$ and diffusivity $1/4$, including
single-bond integrated transport in dimension one for local Gibbs data.
Chen~\cite{Chen} gives a nonlinear Hamiltonian collision chain with
bond memories, a stationary reservoir current
$(T_{\rm left}-T_{\rm right})/(N+2)$ and unit conductivity in the
normalization of that model. These are constant-conductivity examples.
Here a change of collision law changes the temperature dependence of
the bulk flux while leaving the one-site energy distribution unchanged.
Our observable is the integrated current in a closed system. The
coefficient in \eqref{eq:law} is identified directly in the macroscopic
evolution.

The proof has three ingredients. We invert the angular average of a
collision and control the second moment of its transfer. We then classify
finite-entropy stationary laws by isolating individual on-site Hamiltonian
flows. Finally, a quadratic estimate on a spatial primitive of the
energy error selects a single temperature from each stationary mixture.
Its quadratic variation contributes at leading order. The line admits
an exact one-cut martingale argument. The ring requires estimates of
oscillatory integrals because a moving control returns many times
before the end of the observation window.

\section{From a prescribed transfer to a smooth collision}\label{sec:abel}

\subsection{Inversion and regularity}
For two modes write
\[
 a=|z_1|^2,\quad b'=|z_2|^2,\quad s=(a+b')/2,\quad
 \delta=(a-b')/2,\quad X+\mathrm iY=\overline z_1 z_2,\quad
 \rho^2=ab'=s^2-\delta^2 .
\]
The prime on $b'$ distinguishes a scalar energy from the controls $b$.

\begin{lemma}\label{lem:Abel}
The function $R_h$ is smooth up to the closed cone $s\ge |X|$ and even
in $X$. For all nonnegative integers $l,j$ it satisfies
\begin{equation}\label{eq:der}
 |\partial_s^l\partial_X^j(R_h-p)(s,X)|
       \le C_{lj}(1+s)^{-1-l-j/2}.
\end{equation}
For $0\le\rho\le s$,
\begin{equation}\label{eq:abel}
 \int_0^{2\pi}R_h(s,\rho\cos\varphi)\frac{\dd\varphi}{2\pi}
       =F_h(s,\rho^2).
\end{equation}
The average determines its continuous even integrand uniquely as a
function of $X$ on $[-s,s]$.
\end{lemma}

\begin{proof}
First extend $h$ smoothly a little to the left of zero, using the
half-line extension theorem~\cite{Seeley}. For any fixed finite
differentiability order $k$ one can instead use
$\sum_{\nu=1}^{k+1}a_\nu h(-\nu x)$ for $x<0$, with
$\sum_\nu a_\nu(-\nu)^j=1$ for $0\le j\le k$.
This Vandermonde system matches all required jets. Now
\[
 D(s,d)=\tfrac12\int_{-1}^{1}h'(s+\theta d)\dd\theta
\]
is smooth and even in $d$ near every physical pair, including $(0,0)$.
For a smooth even function $D$, $(2d)^{-1}\partial_dD$ extends
smoothly and evenly across zero by the formula
$\tfrac12\int_0^1 D_{dd}(s,td)\dd t$. Iteration, also after any
$s$ derivative, proves smoothness in $(s,d^2)$ up to $d^2=0$.
Extend across that face to the desired order by the same reflection
formula before substituting $d^2=s^2-u$. This proves the asserted
regularity of $F_h$ and, by integration with the integrable weight
in \eqref{eq:Rh}, of $R_h$, including $|X|=s$ and the vertex.
All physical jets are determined by values from the interior.

For an even function $g(X)$ the angle average at $\rho=\sqrt u>0$
equals
\[
 \frac1\pi\int_0^u \frac{g(\sqrt v)}{\sqrt{v(u-v)}}\dd v .
\]
The integral term in $R_h(s,\sqrt v)$ is
$\sqrt v\int_0^v \partial_u F_h(s,w)(v-w)^{-1/2}\dd w$.
Interchanging the two integrals and using
$\int_w^u[(v-w)(u-v)]^{-1/2}\dd v=\pi$ proves \eqref{eq:abel}.
Applying the same square-root integration once more to a zero
average gives $\int_0^u g(\sqrt v)v^{-1/2}\dd v=0$, proving
uniqueness. Continuity covers zero. In particular, $\rho=s$ gives
$\sigma\le h'(s)\le 1-\sigma$.

It remains to check \eqref{eq:der} at large $s$. For the part $H$
of \eqref{eq:h}, denote its divided difference by $F_H$.
For $s\ge 2R_*+1$ its support in $u$ is contained in $[0,2sR_*]$.
There the smaller endpoint is $u/(s+\sqrt{s^2-u})$. In variables
$y=u/s$ and $s$ it equals $y/(1+\sqrt{1-y/s})$, while the denominator
of the divided difference is $2s\sqrt{1-y/s}$.
Thus $F_H(s,sy)=s^{-1}B(s,y)$, where $B$ is supported in $0\le y\le
2R_*$ and all $(s\partial_s)^l\partial_y^j B$ at fixed $y$ are
uniformly bounded. The function is zero with all jets at the outer
support boundary. With $t=X/\sqrt{s}$, the nonconstant integral term
for this part, multiplied by $s$, becomes
\[
 t^2\int_0^1 B_y(s,t^2 r)\frac{\dd r}{\sqrt{1-r}} .
\]
All derivatives at bounded $t$ are bounded. At large $|t|$, the
integration is restricted to $r\le 2R_*/t^2\le1/2$.
Derivatives $t\partial_t$ only insert bounded powers of $t^2r$
inside the integral, and the length cancels the prefactor.
Converting to ordinary derivatives and using
$s\partial_s|_X=s\partial_s|_t-\tfrac12 t\partial_t$ proves
\eqref{eq:der} for this part.

For $a/(1+a)$ the divided difference is $(1+2s+u)^{-1}$.
Writing $A_0=1+2s$ and $t=X/\sqrt{A_0}$ gives
\begin{equation}\label{eq:rat}
 R(s,X)=A_0^{-1}\left[1-t^2\int_0^1
 \frac{\dd r}{(1+t^2r)^2\sqrt{1-r}}\right]
 =\frac1{A_0}\left[\frac1{1+t^2}
 -\frac{t\,\operatorname{arsinh}t}{(1+t^2)^{3/2}}\right].
\end{equation}
For the second equality put $r=1-y^2$ and integrate the squared
reciprocal quadratic. All Euler derivatives of the bracket are
bounded at infinity, and the ordinary derivatives are bounded near
zero. Scaling $(s,X)$ by $1/L_\nu$ handles the other rational terms.
Linearity completes the proof.
\end{proof}

\begin{example}\label{ex:examples}
The last bracket in \eqref{eq:rat} has absolute value at most one,
since $|\operatorname{arsinh}t|\le |t|$. This verifies the range
of $\varepsilon$ in the introduction. In that example
$\kappa(T)=p+\varepsilon\int_0^\infty y(1+Ty)^{-2}e^{-y}\dd y$,
which has the claimed limits and strictly negative derivative.
Alternatively, take $H(0)=0$ and $H'$ a nonnegative smooth bump of
positive integral supported in a compact subset of $(0,\infty)$.
Multiply $H$ by a small positive constant. Lemma~\ref{lem:Abel}
bounds its contribution to $R_h$ uniformly, so \eqref{eq:gap} holds.
Then $\kappa(T)>p$ at every positive $T$, with limit $p$ at both
ends by dominated convergence.
\end{example}

\subsection{The Hamiltonian collision}
Use $z=(Q+\mathrm iP)/\sqrt2=\sqrt I e^{-\mathrm iq}$ with
$\dot Q=\partial_P\mathcal H$. Set
\begin{equation}\label{eq:A}
 \alpha(s,X)=\arccos(1-2R_h(s,X)),\qquad
 A(s,X)=\int_0^X\alpha(s,y)\dd y .
\end{equation}
The gap keeps $\alpha$ in a compact subinterval of $(0,\pi)$.
The difference from $\alpha_p=\arccos(1-2p)$ satisfies
\eqref{eq:der} by the chain rule. In particular $A_X=O(1)$,
$A_s=O((1+s)^{-1})$, $A_{XX}=O((1+s)^{-3/2})$ and
$A_{sX},A_{ss}=O((1+s)^{-2})$, using $|X|\le s$.
Both $s,X$ have constant Hessians and gradients of size $O(\sqrt s)$
in the physical coordinates. Hence $A(s,X)$ has bounded physical
Hessian. Its vector field is globally Lipschitz and its time-one
map and inverse have bounded Lipschitz constants. Every fixed-order
derivative of the following explicit map grows at most polynomially.

Since $s$ and $X$ Poisson commute, both are constant along the flow.
Solving the two linear equations with these fixed coefficients gives
\begin{equation}\label{eq:collision}
 z^{\rm out}=e^{-\mathrm i A_s/2}
 \left(\cos(\alpha/2)\mathbf1-
       \mathrm i\sin(\alpha/2)\begin{pmatrix}0&1\\1&0\end{pmatrix}\right)z,
 \qquad a^{\rm out}=s+\delta\cos\alpha+Y\sin\alpha .
\end{equation}
We apply this flow after multiplying the first input by $e^{\mathrm i\omega}$.
Thus $X+\mathrm iY=\rho e^{\mathrm i\varphi}$ with
$\varphi=q_1-q_2-\omega$ in terms of the pre-phase angles.
With the two incident modes fixed, integration in uniform $\omega$
annihilates the term odd in $Y$. By \eqref{eq:abel} the transfer
$d=a-a^{\rm out}$ satisfies
\begin{equation}\label{eq:onebond}
 \int d\,\frac{\dd\omega}{2\pi}=2\delta F_h(s,ab')=h(a)-h(b').
\end{equation}
In this class of rotations the mean transfer fixes the even part
of $(1-\cos\alpha)/2$ by the uniqueness in Lemma~\ref{lem:Abel},
using unequal energies first and then continuity.

\section{One period of the chain}\label{sec:model}

\subsection{The reduced map}
For each site and each of the five indices $1,2,3,*,\#$ let
$B_{i,\nu}\in\T^2$ be the corresponding coordinate of $b_i$.
The physical part of one step has the following order.
\begin{enumerate}[leftmargin=*,label=\arabic*.]
\item At each site apply the Hamiltonian flows of
\begin{equation}\label{eq:K}
 K_1=1-e^{-I_1},\quad K_2=1-e^{-I_2},\quad
 K_3=e^{-I_1-I_2}\operatorname{Re}(\overline z_1z_2)
\end{equation}
in this order for times $f(B_{i,\nu})=\cos(2\pi B_{i,\nu,1})$,
$\nu=1,2,3$. Denote the combined map by $K$ and its output by $z'$.
Each generator preserves $x_i$ by common phase invariance.
\item Set $\phi_i=2\pi B_{i,*,1}$ and
$\omega_i=2\pi B_{i,\#,1}$. Form the two ports
\begin{equation}\label{eq:ports}
 (z_{i,R},z_{i,L})=
 2^{-1/2}(z'_{i1}+e^{\mathrm i\phi_i}z'_{i2},
          z'_{i1}-e^{\mathrm i\phi_i}z'_{i2}),\qquad
 a_i=|z_{i,R}|^2,\quad b_i^{L}=|z_{i,L}|^2 .
\end{equation}
\item On every pair $(R_i,L_{i+1})$ multiply $R_i$ by
$e^{\mathrm i\omega_i}$ and apply \eqref{eq:collision}. The pairs
are disjoint. Keep the outputs in their original slots, called
$1,2$ at the next step. Set $d_i=a_i-a_i^{\rm out}$. Then
\begin{equation}\label{eq:conserve}
 x_i^+=x_i+d_{i-1}-d_i,\qquad |d_i|\le x_i+x_{i+1}.
\end{equation}
\end{enumerate}
At the end of the step update all five control fields by the same map
$\cB$,
\begin{equation}\label{eq:M}
 B_{i+c,\nu}^{+}=M B_{i,\nu}\pmod{\Z^2},\qquad
 M=\begin{pmatrix}m&1\\m^2-1&m\end{pmatrix},\qquad
 \la=m+\sqrt{m^2-1}.
\end{equation}
The speed $c$ is a fixed integer at least four. Write $F$ for the
whole step. We may include a fixed common phase rotation of all modes
at the end, as in the suspension below.

The physical evolution at fixed controls and its inverse propagate
dependence by at most one site per step. The fields in \eqref{eq:K}
and their first derivatives are bounded, since the nonzero derivatives
of each generator are polynomials times Gaussian factors in the
variables differentiated. The other gates are unitary or have the
bounds proved after \eqref{eq:A}. Choose $L>1$ bounding the Lipschitz
constants in the maximum of the site norms for both directions of
one physical step, including partial steps. Such a bound follows by
multiplying the gate bounds and allowing a fixed factor for regrouping
the two ports. Choose the integer $m\ge2$ so that
\begin{equation}\label{eq:expansion}
                      \la>\max(\pi,L).
\end{equation}
The bound $L$ depends on the physical gates and is independent of
$m,N$ and the initial state. The choice is made once. No uniform
sensitivity to changes of the two phase controls is assumed.

At fixed $b$ every step preserves $\Gamma_T$ for every $T>0$.
Indeed, each on-site gate preserves volume and site energy, and the
last layer acts on disjoint pairs with product Gaussian density
depending only on pair energy. This proves the assertion also for
the infinite product by testing finite sets of output modes.
The inverse has the same properties. Since $\det M=1$, $F$ preserves
$\pi_T$ and has a finite-range inverse.

\subsection{Autonomous realization on finite rings}
Supply each $B$ with a conjugate $Y_B\in\T^2$ and symplectic form
$\sum_j dB_j\wedge d(Y_B)_j$. The time-one flow of $f(B)K_\nu$
subtracts $\nabla f(B)K_\nu$ from $Y_B$ and fixes $B$.
For a phase $e^{2\pi\mathrm i B_1}$ use the local Hamiltonian
$-2\pi B_1 I$ on the corresponding mode, adding $2\pi I$ to
$(Y_B)_1$. Changing a lift by an integer does not change the map.
The constant unitary transformation and the collision are symplectic.
Update $Y_B$ by $M^{-\top}$ with the same translation as $B$.
The resulting symplectic map $\widetilde F$ preserves total energy
and commutes with common phase rotations. Its projection to $(b,z)$
is closed.

Adjoin a phase $u$ of period one and $J>0$ with form $du\wedge dJ$.
Identify the coordinates just after the section $u=0$ with the
coordinates just before it by $\widetilde F$, using the same transition
on overlapping collars, independent of $u,J$. The local Hamiltonian
\[
                       \mathcal H=J+\sum_i x_i
\]
is globally smooth. In a chart $\dot u=1$, $\dot z=-\mathrm i z$,
and the other variables are fixed. Consequently the return map is
the stated step with a common rotation. The flow is complete since
$J$ is constant and the mode energy bounds every physical coordinate
on a finite ring. The single clock contributes no extensive heat
capacity. We use only the reduced map and local observations on the line.
Neither the initial conjugate torus variables nor the clock action enter
the reduced equations. The clock may be fixed at a section and its
action taken fixed independently of $N$.

For smooth energy and flux readings, use signed time $w$ about a
section and a smooth switch $\xi$ from zero to one constant near the
ends of a collar of width less than one. In pre-section coordinates set
$e_i=x_i^-+\xi(w)(x_i^+-x_i^-)$ and $j_i=\xi'(w)d_i$, with zero
current outside the collars. The transfer is invariant under a common
rotation, so $\dot e_i=j_{i-1}-j_i$. We return to the endpoint
errors in Section~\ref{sec:paths}.

\subsection{Averaged flux and coercivity}\label{sec:coercive}
At fixed post-$K$ inputs use $\ang_i$ for integration over the
three independent uniform angles $(\phi_i,\omega_i,\phi_{i+1})$.
This is an operator on a local function. Its relation to expectations
along actual orbits is established separately below. Define
\begin{align}
 H_i&=\int h(a_i)\frac{\dd\phi_i}{2\pi}
     =\int h(b_i^{L})\frac{\dd\phi_i}{2\pi},&
 \ang_i d_i&=H_i-H_{i+1},\label{eq:drift}\\
 B_i^{\rm en}&=x_i H_i-\tfrac12\ang_i(d_i^2),&
 \widehat B_i&=B_i^{\rm en}+\tfrac{3p}{16}(x_{i+1}^2-x_i^2).
                                                    \label{eq:B}
\end{align}
A shift by $\pi$ exchanges the two outgoing ports in the angular
average. Integrating first over the bond phase by \eqref{eq:onebond}
then gives the second identity. These functions depend on the current physical
inputs and the three on-site controls. In particular
$0\le H_i\le x_i$.

\begin{lemma}\label{lem:coercive}
There are constants $c_1>0,C<\infty$ depending only on $h$ and its
gap such that
\begin{equation}\label{eq:coercive}
 \widehat B_i\ge c_1 x_i^2-C,\qquad
 |\widehat B_i|\le C(1+x_i^2+x_{i+1}^2).
\end{equation}
In the homogeneous equilibrium $\pi_T$,
\begin{align}
 \E_T H_i&=G(2T),&
 \Cov_T(x_i,H_i)&=T^2\kappa(T)=\tfrac12\E_T d_i^2,&
 \E_T\widehat B_i&=2T G(2T). \label{eq:equil}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{eq:der} the difference between the transfer and the
constant-angle transfer $d_p$ is bounded by $C s/(1+s)$.
For a pair of energies $a,b'$,
\[
 \int d_p^2\,\frac{\dd\omega}{2\pi}
   =p^2(a-b')^2+2p(1-p)ab'
   \le p\max(p,1-p)(a^2+(b')^2).
\]
Here the sine component has second moment $ab'/2$ before multiplication
by $\sin\alpha_p$. For the bound use $2ab'\le a^2+(b')^2$ when
$1-2p\ge0$ and drop the cross term otherwise. The difference of the
two squares costs at most $C(1+x_i+x_{i+1})$. From \eqref{eq:ports},
\[
 a_i=x_i/2+\operatorname{Re}(\overline z'_{i1}z'_{i2}e^{\mathrm i\phi_i}),
 \qquad \int a_i^2\frac{\dd\phi_i}{2\pi}\le 3x_i^2/8
\]
and the same holds for $b_i^L$. Since $H_i=p x_i/2+O(1)$, retaining $q_p=\max(p,1-p)<1$ gives
\[
 B_i^{\rm en}\ge (p/2)x_i^2-(3p q_p/16)(x_i^2+x_{i+1}^2)
                      -C(1+x_i+x_{i+1}).
\]
The strict inequality $q_p<1$ is useful even for a fixed transfer
law. Young's inequality absorbs the linear terms into
$(3p/16)(1-q_p)(x_i^2+x_{i+1}^2)+C'$.
Adding the difference in \eqref{eq:B} leaves at least
$(p/8)x_i^2-C$. The upper bound follows from \eqref{eq:conserve}.

In equilibrium the ports after splitting are independent complex
Gaussians for every fixed choice of splitting angles. Their squared
moduli are independent exponentials of mean $T$. Thus
$\Cov_T(x_i,H_i)=\Cov_T(a_i,h(a_i))$, since
$x_i=a_i+b_i^L$. Differentiation of the exponential density gives
the latter covariance as $T^2\frac{d}{dT}G(2T)$. The incoming and
outgoing right energies have the same distribution, so
$\E_T d_i^2/2=\E_T(a_i d_i)$. Applying \eqref{eq:onebond} and
independence of the two incident energies gives the same covariance.
The difference of squares in \eqref{eq:B} has zero expectation.
\end{proof}

\section{Stationary laws at finite entropy density}\label{sec:stationary}

This section concerns only the infinite lattice. Fix a reference
$\pi=\pi_{T_\infty}$. For a translation-invariant probability $\mu$
write
\[
 \mathfrak h(\mu)=\lim_{l\to\infty}\frac1l
 D(\mu_{[1,l]}\Vert\pi_{[1,l]})
 =\sup_{l\ge1}\frac1l D(\mu_{[1,l]}\Vert\pi_{[1,l]}).
\]
For disjoint blocks the joint relative entropy equals the sum of
their relative entropies plus their mutual information, as follows
by factoring the density through the product of its marginals.
This gives superadditivity and the displayed supremum formula.
We use the convention $D(\rho\Vert\nu)=\int\log(d\rho/d\nu)\dd\rho$
when $\rho\ll\nu$, and $+\infty$ otherwise. Its variational form on
each finite block is
\[
 D(\rho\Vert\nu)=\sup_g\left\{\int g\dd\rho-\log\int e^g\dd\nu\right\}
\]
over bounded continuous $g$. Jensen's inequality gives the upper
bound for each test, and truncated log densities followed by bounded
continuous approximation in $L^1(\rho+\nu)$ give equality. For a
singular part take arbitrarily large tests on a $\nu$-null set of
positive $\rho$-mass before approximation. This proves lower
semicontinuity, hence also that of $\mathfrak h$, and gives the entropy
inequality used below by truncation.
A finite-range translation-equivariant map preserving the reference
cannot increase $\mathfrak h$, since an output interval of length $l$
uses at most $l+O(1)$ consecutive inputs and entropy decreases under
projection. For $F$ the inverse gives equality. These facts apply also
with independent auxiliary marks carried along.

\begin{proposition}\label{prop:stat}
Suppose $\mu$ is invariant under translations and $F$, has finite
$\mathfrak h$, and has control marginal $\pi_b$. Then for a probability
$\omega$ on $(0,\infty)$,
\[
                  \mu=\int\pi_{a/2}\,\omega(\dd a).
\]
\end{proposition}

\subsection{Invariance under conjugated translations}
Fix one of the three indices of \eqref{eq:K}. With
$e_s=(1,-\sqrt{m^2-1})$ and $e_u=(1,\sqrt{m^2-1})$,
let $T_s(a)$ add $a_i e_s$ to the selected control at every $i$,
for a bounded real sequence $a$. Use $T_u$ for the other direction.
Let $(\tau a)_i=a_{i-1}$. The eigenvalues on $e_s,e_u$ are
$\la^{-1},\la$, respectively. Define
\begin{align}
 S(a)&=\lim_{k\to\infty}F^{-k}T_s(\la^{-k}\tau^{ck}a)F^k,
 \label{eq:S}\\
 U(a)&=\lim_{k\to\infty}F^{k}T_u(\la^{-k}\tau^{-ck}a)F^{-k}.
 \label{eq:U}
\end{align}
On the controls each approximant gives exactly the indicated initial
translation $T_s(a)$ or $T_u(a)$. Adjacent approximants differ in
physical variables by at most $C\|a\|_\infty(L/\la)^k$ uniformly
in the initial state. Indeed, at the extra step the change in a
flow time is at most $2\pi\la^{-k}\|a\|_\infty$ up to a fixed factor,
and the corresponding field in \eqref{eq:K} is bounded. The remaining
$k$ steps use identical controls in the two computations and cost
at most $L^k$. This argument explains why only the three bounded
fields are translated. The estimate applies coordinatewise even to
unbounded configurations.

Consequently the limits are jointly continuous in the product topology
on each bounded parameter box. Taking limits in the finite formulas
gives the additive group laws, inverses, and
\[
 FS(a)F^{-1}=S(\la^{-1}\tau^ca),\qquad
 F^{-1}U(a)F=U(\la^{-1}\tau^{-c}a).
\]
We now prove that every such map preserves $\mu$. Give the $a_i$
independent uniform laws on $[-1,1]$, with product $\eta$ independent
of the state. For fixed real $t$ let $\rho_t$ be the joint law of the
marks and the output of $S(ta)$, and $\mu_t$ the output law. For fixed
marks, every finite approximant preserves $\pi$. On the extended space
it is equivariant and of finite range for fixed $k$, with reference
$\eta\otimes\pi$. Lower semicontinuity gives
\[
 \mathfrak h(\mu_t)\le\mathfrak h(\rho_t)\le\mathfrak h(\mu).
\]
By conjugacy and translation invariance of the mark law,
$\mathfrak h(\mu_t)=\mathfrak h(\mu_{t/\la})$. Iterating and taking
the lower limit at zero proves equality throughout.

The difference of the joint and output block entropies is the mutual
information between marks and output in that block. It is $o(l)$ on a
block of length $l$. For disjoint blocks of length $r$ the chain rule
and independence of the mark blocks bound it below by
$\lfloor l/r\rfloor$ times the mutual information on one such block.
Indeed, if $A_j$ is the mark block and $Y_j$ its output block, then
$I(A_j;Y\mid A_{<j})=I(A_j;Y,A_{<j})\ge I(A_j;Y_j)$ for the full
output $Y$, by independence of $A_j$ and $A_{<j}$.
It follows that every finite mark block is independent of the output
in the same block. Enlarging the block gives independence of the
two entire configurations. Hence $S(ta)_*\mu=\mu_t$ for almost every
$a$. Continuity against bounded continuous cylinder tests and full
support of $\eta$ give this for every $a$ in the box. At $a=0$
the common value is $\mu$. Vary $t$ to cover all bounded sequences.
The same proof with $F^{-1}$ applies to $U$.

\subsection{Isolating one occurrence of a control}\label{sec:isolate}
Consider just one selected initial coordinate $B$ at site $i_0$.
At time $n\in\Z$ it acts at $i_0+cn$ with time
$f_n(B)=\cos(2\pi(M^n B)_1)$. In the physical evolution with all
controls fixed let $D_n$ carry time-zero inputs to just before that
substep, using inverse steps for negative times. For the corresponding
single-site flow $\Phi$ set
\[
 V_n(t)=D_n^{-1}\Phi_{i_0+cn}(t)D_n,\qquad
 \sup_z\|V_n(t)z-z\|_\infty\le C L^{|n|}|t|.
\]
The $V_n$ commute with one another and do not depend on $B$. To see
this for $n<l$, pull the action at $l$ back through the intervening
gates. Conjugation by a layer of disjoint gates adds only gates touching
the current support, including the variables on which the action
depends. A site layer does not enlarge the site interval. A bond layer
enlarges it by at most one on either side. At time $n$ this leaves
the operation within $l-n$ sites of $i_0+cl$, disjoint from $i_0+cn$.
The forward argument is identical. Hence changing any other occurrence
of the selected control has no effect on the conjugated flow. If the
inverse path crosses its own occurrence, that gate commutes with
$\Phi$. The statements hold on every finite time window.

For a single-site shift by $s e_s$ the $k$th physical approximant in
\eqref{eq:S} is therefore the product of
$V_n(f_n(B)-f_n(B+s e_s))$ for $0\le n<k$.
For a shift by $u e_u$ in \eqref{eq:U} the factors are
$V_n(f_n(B+u e_u)-f_n(B))$ for $-k\le n<0$.
These formulas follow by cancelling unchanged gates in the two paths,
using commutation to collect the changed ones. Write $\Delta_s,\Delta_u$
for forward differences in these two directions. Apply, in temporal
order, $S(s),U(u),S(-s),U(-u)$, with site and direction implicit.
The control returns to $B$. For $n\ge0$ the two contributions are
$f_n(B)-f_n(B+s e_s)$ and
$f_n(B+s e_s+u e_u)-f_n(B+u e_u)$, and for $n<0$ the two $U$
terms give the same mixed difference. If $W$ is this word, applying
$S(s),W,S(-s),W^{-1}$ takes another difference in $s$.
Induction gives $\mu$-preserving transformations fixing the controls,
whose physical actions are
\begin{equation}\label{eq:word}
            \prod_{n\in\Z} V_n(\Delta_s^r\Delta_u f_n(B)),
                       \qquad r\ge1.
\end{equation}
The algebra uses a common finite depth first, followed by the
continuous limits \eqref{eq:S}--\eqref{eq:U}. Only the limiting words
are asserted to preserve $\mu$.

Set $s=1/2$. For $n\ne0$,
\[
 |e^{\pi\mathrm i\la^{-n}}-1|\le\pi\la^{-|n|}.
\]
For $n<0$ this follows because $\la^{|n|}+\la^{-|n|}$ is an even
integer, by the recurrence with initial values $2,2m$ and coefficients
$2m,-1$. At zero the difference multiplier is $-2$.
With $u=t(-2)^{-r}$, the time of $V_0$ tends to $t\partial_1 f(B)$.
Place this factor first. The remaining displacement in \eqref{eq:word}
is at most
\[
 C\sum_{n\ge1}L^n(\pi\la^{-n})^r
   = C\,\frac{L(\pi/\la)^r}{1-L/\la^r}\longrightarrow0
\]
by \eqref{eq:expansion}. This bounds both tails and justifies their
use without any regularity of the conditional measures.

Disintegrate $\mu$ over $b$ as $\mu_b$. Since the last limiting map
fixes $b$, its action preserves $\mu_b$ for almost every $b$.
Use countably many rational $t$ and then continuity. The derivative
$\partial_1 f(B)$ vanishes on a Haar-null set, so every time of the
conjugated zero-step flow is available. At the first substep $D_0$
is the identity. Inducting over the three substeps removes the preceding
on-site maps from each conjugation, since they already preserve the
conditional law. This gives invariance under each of the three
individual flows at every site on a common full-measure set of $b$.

\subsection{From on-site invariance to Gibbs measures}
The first two flows rotate the two phases at positive speeds
$e^{-I_j}$. Disintegrating with respect to the actions and all other
coordinates gives invariance under the full phase circles. Thus all
finite sets of phases are conditionally independent uniform variables
given the actions and $b$. Coordinate axes have zero mass by finite
block entropy, also conditionally for almost every $b$.

Here is a useful calculation for any two active actions $a,b'$.
Let $D=\partial_a-\partial_{b'}$, let $\varphi$ be their phase
difference with a fixed shift, and suppose that the flow generated by
$U(a,b',\varphi)$ preserves the law. Test its infinitesimal invariance
with $\psi\,\partial_\varphi U$, where $\psi$ is a smooth function of
the actions compactly supported in their open orthant. Other action
variables may enter $\psi$. The bracket is
\[
 \partial_\varphi\bigl(\psi\,\partial_\varphi U\, DU\bigr)
           -D\bigl(\psi\,(\partial_\varphi U)^2\bigr).
\]
Integrating the first term in the uniform angle yields
\begin{equation}\label{eq:poisson}
 \int D(\psi\,C_U)\dd\mu_b^I=0,\qquad
 C_U=\int_0^{2\pi}(\partial_\varphi U)^2\frac{\dd\varphi}{2\pi},
\end{equation}
where $\mu_b^I$ denotes the action marginal. Compact support away from
the axes permits differentiation of the test. For $K_3$ the amplitude
of the cosine is $e^{-a-b'}\sqrt{ab'}$, so $C_U>0$ in the interior.
We can divide a test by it. Thus the action law has zero distributional
derivative in every within-site exchange direction.

For completeness, in coordinates consisting of the total action in
each connected component and complementary linear coordinates, these
derivatives span all the latter directions. On each interior rectangular
box, use products of tests in totals and complementary coordinates
and disintegrate over the totals. A countable family of rational boxes
and dense tests gives zero derivatives in almost every section.
Convolution on smaller boxes makes the conditional distribution constant
there. Overlapping boxes and convexity of the positive sections give
constant density throughout each section, with no boundary mass.
This argument uses no assumed conditional density. In particular
given site totals the action splits at distinct sites are independent
uniform splits on finite blocks. Together with the phases this is the
uniform law on each complex sphere. The argument allows extra sites
in the test and hence gives invariance under any layer of specified
sitewise volume-preserving maps preserving each total.

At fixed $b$, remove $K$ and \eqref{eq:ports} from the input using
this invariance. If $B_b$ denotes the bond layer including its phases,
stationarity now gives $\mu_{\cB b}=(B_b)_*\mu_b$ in port coordinates,
up to an immaterial common rotation. Both conditional laws have the
sitewise invariance just proved. Pull back an output rotation of the
single slot $R_i$. The remaining bonds cancel because they are disjoint,
and the pulled-back Hamiltonian is $U=a^{\rm out}$ from
\eqref{eq:collision}, with $\varphi=q_R-q_L-\omega_i$.
At $\varphi=\pm\pi/2$ its two values differ by
$2\sqrt{ab'}\sin\alpha(s,0)>0$. Hence $C_U>0$ in \eqref{eq:poisson}
for the bond as well. On a finite interval the on-site and internal
bond edges connect all its modes. The same distributional argument
now gives the uniform simplex of all actions at fixed interval total.

To finish Proposition~\ref{prop:stat}, take increasing intervals of
$l$ sites. For almost every $b$ the site means of $\mu_b$ are finite
by the one-site entropy bound and an exponential moment of the
reference. They are equal by the simplex symmetry. Thus the laws of
the total divided by $l$ are tight. Given total $la$, the first $k$
specified actions have density, for $k<2l$,
\[
 \frac{(2l-1)!}{(2l-k-1)!(la)^k}
 \left(1-\frac{\sum_{j=1}^k I_j}{la}\right)_+^{2l-k-1}
\]
on the positive orthant (take $2l>k+1$). This follows by taking
volumes of the remaining simplices. For $a$ in a compact subset of
$(0,\infty)$ it converges uniformly on bounded sets to the product
of $k$ exponential densities of mean $a/2$. Their first moments
control the tails uniformly. As $a\downarrow0$ the same moment bound
gives the zero configuration, which can have no weight in the limit
by absolute continuity of the one-site marginal. Each subsequential
limit therefore gives $\mu_b$ as a mixture of $\Gamma_{a/2}$.
The mixing law is unique, being the distribution of the limiting
empirical energy by the product strong law. Translation covariance
makes this law a translation-invariant function of $b$ (test against
a countable determining class). Product Haar measure is ergodic,
so the mixing law is constant almost surely. This proves the proposition.
\hfill$\square$

\section{Macroscopic comparison and preparation}\label{sec:prep}

By \eqref{eq:G}, $\sigma/2\le G'\le(1-\sigma)/2$, and $G$ is smooth
for positive arguments. The maximum principle keeps $v$ between the
positive minimum and the maximum of $v_0$. Standard scalar uniformly
parabolic theory~\cite{LSU} gives a unique bounded smooth solution in
this range, with bounded derivatives of every required fixed order on
each $[0,S]$. More explicitly, $w=G(v)$ satisfies
$w_t=G'(G^{-1}(w))w_{XX}$ with smooth coefficient bounded away from
zero on the range. The equation for $w_X$ is in divergence form with
the same coefficient and the maximum principle bounds $w_X$ by its
initial supremum in absolute value. To see the time regularity needed
for continuation, convolve $v$ in space with a smooth probability kernel
of radius $\delta$. The spatial Lipschitz bound gives a uniform error
$O(\delta)$, while $v_t=\partial_X w_X$ bounds the time derivative
of the convolution by $C/\delta$. Taking $\delta=\sqrt{|t-s|}$ for
short increments gives a uniform time modulus $C\sqrt{|t-s|}$.
The coefficient in the $w$ equation is therefore parabolically
H\"older continuous. Interior and initial-time Schauder estimates,
followed by differentiation and continuation, apply uniformly on
translated intervals, or periodically, with smooth initial data. Constants below may depend on the fixed
profile, $S$, $T_\infty$, the entropy bound, $h,\sigma,c,m,L$,
and on specified weights or energy caps, never on $N$ or a step in
the window.

\subsection{The discrete primitive}
Write $K_S=\lfloor SN^2\rfloor$ and use
\begin{align}
 v_i^n&=N\int_{X_{i-1}}^{X_i}v(t_n,X)\dd X,\qquad
 G_i^n=G(v_i^n),\label{eq:cells}\\
 u_i^n&=-N\int_{t_n}^{t_{n+1}}\partial_X G(v)(t,X_i)\dd t,
 &r_i^n&=u_i^n-(G_i^n-G_{i+1}^n).\label{eq:u}
\end{align}
Integration gives $v_i^{n+1}-v_i^n=u_{i-1}^n-u_i^n$.
Taylor expansion about $X_i$ gives
$v_i^n=v(t_n,X_i)-v_X(t_n,X_i)/(2N)+O_S(N^{-2})$ and the opposite
first-order sign for $v_{i+1}^n$. Thus $|r_i^n|\le C_S N^{-2}$
and $|u_i^n|\le C_S/N$.

On the line put $m_N=0$. On the ring put
$m_N=N^{-1}\sum_i(x_i^0-v_i^0)$, constant under the dynamics.
Anchor $P_0^0=0$ and define the primitive by
\begin{equation}\label{eq:P}
 P_i^n-P_{i-1}^n=x_i^n-v_i^n-m_N,\qquad
 P_i^{n+1}=P_i^n-d_i^n+u_i^n.
\end{equation}
The first relation defines the initial primitive and follows at later
times from the second by conservation. It is periodic on the ring.
Its time update keeps the entire integrated current.

\subsection{Conditioning only the initial physical variables}
On the ring condition on $\sum_i x_i^0\le C_0 N$ with
$C_0>\int_\T v_0\dd X$. This event has probability tending to one.
Then $m_N\to0$ in $L^1$, and
$\E N^{-3}\sum_i(P_i^0)^2\to0$. Indeed the empirical cumulative
functions converge uniformly in probability to the continuous limiting
integral by monotonicity and a finite partition. The cap bounds the
normalized primitives uniformly.

On the line set
\[
 \chi(X)=e^{-\sqrt{1+X^2}},\quad \chi_i=\chi(X_i),\quad
 p_i^n=P_i^n/N,\quad \langle f\rangle=N^{-1}\sum_i\chi_i f_i,\qquad
 A_n=\tfrac12\langle(p^n)^2\rangle .
\]
The notation $p_i^n$ is distinct from the constant slope $p$ in
\eqref{eq:h}. We first show that $A_0\to0$ in probability.
The same cumulative-function argument applies on compact intervals.
For finite $D\subset\Z$, applying the entropy inequality to
$\delta\sum_{i\in D}x_i^0$ with $0<\delta<1/T_\infty$ gives
\[
 \delta\,\E\sum_{i\in D}x_i^0\le CN-2|D|\log(1-\delta T_\infty).
\]
For every $j\ge j_0$ bound the sum on $|i|\le2^{j+1}N$ by
$C' N2^{2j}$. By Markov's inequality the probability that any bound
fails is at most $C2^{-j_0}$. On their intersection
$|p_i^0|\le C''2^{2j}$ in each annulus
$2^j N\le |i|\le2^{j+1}N$, whose weighted square contributions
are bounded by $C2^{5j}e^{-2^j}$. This proves the assertion.
Condition on $A_0\le\epsilon_N$ for a deterministic
$\epsilon_N\downarrow0$ sufficiently slow. Then $\E A_0=o(1)$.
For fixed $N$ the expected weighted second moment of $x^0$ is finite
by the first equation in \eqref{eq:P}. It remains finite at each
finite step by $x_i^{n+1}\le x_{i-1}^n+x_i^n+x_{i+1}^n$ and bounded
ratios of neighboring weights. Equation~\eqref{eq:P} does the same
for $p^n$, justifying the weighted summations below.

In either geometry the conditioning leaves $\pi_b$ independent of
the initial physical state. If the event has probability $q$, its
conditional entropy relative to the original reference is at most
$(CN+\log 2)/q$ by the entropy chain rule for the event indicator.
The full relative entropy stays $O(N)$ at every step by invertibility
and preservation of the reference. Expectations and probabilities
below refer to these conditioned laws until we remove the events.
On the ring set $\chi_i=1$ and use the same notation $p_i^n$,
$\langle\cdot\rangle$, $A_n$ with sums over one period.

\section{Angular averaging along actual orbits}\label{sec:angular}

\subsection{A single cut on the line}
Reveal the initial physical state and all three on-site control fields.
The two other control fields move with label $\ell=i-cn$ for the
angles used at site $i$ in step $n$. For a fixed cut $i$ reveal
their initial values for labels strictly greater than $i+1-cn$.
Both post-$K$ inputs at the cut and $P_i^n$ are now known.
Indeed at time $n-h$ with $h\ge1$ the smallest possible earlier
label in the incident past is
$i-h-c(n-h)=i-cn+(c-1)h>i+1-cn$. This also bounds the labels
in the previous currents at that cut. The two labels $i-cn$ and
$i+1-cn$ still carry independent Haar inputs, whose images under
$M^n$ are Haar. At the next step both used labels have been revealed.
With $\E_i^n$ denoting this conditioning,
\begin{equation}\label{eq:mart}
 \eta_i^n=d_i^n-H_i^n+H_{i+1}^n,\qquad
 \E_i^n\eta_i^n=0,\qquad \E_i^n[(d_i^n)^2]=\ang_i((d_i^n)^2).
\end{equation}
This filtration is specific to the cut. We do not use spatial
independence of the increments.

\subsection{Derivative bounds on the ring}
All labels now belong to $\Z/N\Z$. Integrations in this subsection
can be made at fixed initial physical state under the cap and fixed
three on-site control fields. Denote differentiation of one of the
two remaining initial controls at label $\ell$ along $e_u$ by
$\partial_\ell$, specifying the type when needed. A perturbation at
step $n-h$ occurs at $\ell+c(n-h)$. In order to reach the input at
site $i+e$, $e=0,1$, in step $n$, it is necessary that
\begin{equation}\label{eq:path}
 i-cn+e\equiv\ell-ch+v'\pmod N,\qquad |v'|\le h,\qquad h\ge1 .
\end{equation}
The first step includes the bond on which the phase acts. A post-$K$
input depends on no current splitting or bond angles. For a direct
angle one must also allow $h=0$ at its own label.

Let $R$ be a smooth function of the two post-$K$ inputs with value
and first derivatives at most polynomial in $N$ under the cap.
If \eqref{eq:path} is impossible for $1\le h\le D$ at the inputs
used, then
\begin{equation}\label{eq:derpath}
 |\partial_\ell R|\le C N^C\la^n (L/\la)^D .
\end{equation}
At step $n-h$ the derivative of a control phase costs $2\pi\la^{n-h}$,
the phase gate costs at most $C\sqrt N$ by the cap, and propagation
costs at most $C L^h$. Summing the geometric series proves the bound.
Use $D=0$ for a crude estimate and zero derivative when all earlier
steps are excluded. The same reasoning covers a direct angle if the
zero-step possibility is excluded. In the following we use
\[
 D_N=\left\lfloor\frac{N}{3(c+1)}\right\rfloor,\qquad
 \gamma=\frac{\log(\la/L)}{3(c+1)}>0.
\]
For either cut label $\ell=i-cn$ or $i+1-cn$, paths to either input
are excluded up to $D_N$, since $(c-1)h>1$ and $(c+1)h+1<N$.
The same bound \eqref{eq:derpath} with $D_N$ holds for $P_i^n$.
In its sum of earlier currents any occurrence of the selected control
$h$ steps in the past must reach a site of that cut by the earlier
current time, hence also meets the necessary distance bound for $h$
steps. The initial primitive is independent of these controls.
Summing over at most $SN^2$ currents costs only a polynomial factor.
The cap also gives $|P_i^n|\le C_S N^3$ directly.

\subsection{Fourier bounds in two and three variables}
We distinguish two expansions. With the post-$K$ modes fixed, expand
$d_i$, $d_i^2$ or $\eta_i$ in
$(\phi_i,\omega_i,\phi_{i+1})$ on the three-angle torus. For the
two-angle expansion write, suppressing time,
\begin{align*}
 \alpha_i^*&=h(a_i)-H_i,\qquad \beta_i^*=h(b_i^L)-H_i,\\
 \zeta_i&=d_i-h(a_i)+h(b_{i+1}^L).
\end{align*}
Then
\begin{equation}\label{eq:center}
 Z_{ni}(f)=f_{ni}(\alpha_i^*+\zeta_i)-f_{n,i-1}\beta_i^*,
 \qquad \sum_i f_{ni}\eta_i^n=\sum_i Z_{ni}(f).
\end{equation}
Here $f_{ni}$ is any bounded deterministic array.
For $Z_{ni}$ expand only in $(\phi_i,\omega_i)$, retaining
$\phi_{i+1}$ as a parameter. Equation~\eqref{eq:onebond} gives
zero mean of $\zeta_i$ over $\omega_i$ for every pair of splitting
angles, and each starred term has zero mean over $\phi_i$. Thus the
two-angle constant coefficient vanishes for every neighbor angle.
In particular $\eta_i$ by itself need not have this property.

In either expansion let $A_k$ be the coefficient, with dimension
$r=3$ or $r=2$, respectively, and let $\nabla_{\rm in}$ denote real
input derivatives. For every fixed $q\ge0$,
\begin{equation}\label{eq:four}
 \sum_{k\in\Z^r}(1+|k|)^q
  \left(|A_k|+|\nabla_{\rm in} A_k|
         +\one_{\{r=2\}}|\partial_{\phi_{i+1}} A_k|\right)
 \le C_q N^{C_q},\qquad r\in\{2,3\},
\end{equation}
where the last term is omitted in dimension three.
Indeed all fixed derivatives of \eqref{eq:ports} and
\eqref{eq:collision} on inputs of size $O(\sqrt N)$ are polynomially
bounded by Lemma~\ref{lem:Abel}. Apply $(1-\Delta_{\rm angles})^j$
under the Fourier integral with integer order $j>(q+r)/2$, also to
the indicated input derivatives. In using \eqref{eq:four} one may
take the supremum of each coefficient over these inputs before
summing, by this same estimate. The polynomial exponents may depend
on the fixed order.

For a nonzero integer frequency $a$ in a chosen initial torus $B$,
integration by parts on $\T^2$ gives
\begin{equation}\label{eq:ibp}
 \left|\int R\,e^{2\pi\mathrm i a(M^n B)_1}\dd B\right|
 \le\frac{\|\partial_{e_u}R\|_\infty}{2\pi |a|\la^n}.
\end{equation}
Integrality of $M$ makes the exponential periodic, and
$(M^n e_u)_1=\la^n$ gives the denominator.
In the three-angle expansion of a single cut the three controls
are distinct. Choose any nonzero component. Its derivative on the
coefficient or $P_i^n$ is bounded by \eqref{eq:derpath} with $D_N$,
and the other explicit phases have zero derivative in that control.
The constant coefficient is the frozen angular average. Summing
\eqref{eq:ibp} by \eqref{eq:four} yields, uniformly in the window,
\begin{equation}\label{eq:single}
 |\E[P_i^n\eta_i^n]|+
 \left|\E\big[(d_i^n)^2-\ang_i((d_i^n)^2)\big]\right|
       \le C N^C e^{-\gamma N}.
\end{equation}
This estimate is an integral against the original initial Haar law.
Conditioning on the full past would invalidate the argument.

\subsection{Two distinct centers on the ring}\label{sec:two}
We claim that for $\sup|f_{ni}|\le1$ and distinct $(n,i),(r,j)$,
\begin{equation}\label{eq:two}
       |\E Z_{ni}(f)Z_{rj}(f)|\le C N^C e^{-a_0 N}
\end{equation}
with $a_0>0$ fixed. Suppose $n\ge r$, write
$\ell=i-cn,\ell'=j-cr$, and choose
\begin{equation}\label{eq:small}
 0<\epsilon_0<\frac{\gamma}{2\log\la}.
\end{equation}
If $n-r>\epsilon_0 N$, expand only the later term in its two center
angles and differentiate in a nonzero component. The later coefficient
has no direct dependence on that control from its neighbor angle.
Its derivative has the long exclusion $D_N$. The earlier factor,
including its direct angles, has derivative at most $C N^C\la^r$.
After division by $\la^n$ the cost is bounded by a polynomial times
$e^{-\gamma N}+\la^{-\epsilon_0 N}$.

Suppose $n-r\le\epsilon_0 N$ and $\ell\ne\ell'$. Choose one center
so that moving to the left in label coordinates from it to the other
requires at least $N/2$ steps. Call the chosen label $l$ and the
other $l'$. Then $l\ne l'+1$ modulo $N$, for large $N$.
The other input labels are $l',l'+1$, at leftward distance at least
$N/2-1$. Equation~\eqref{eq:path} covers at most $(c+1)D_N$ leftward
steps. Thus the chosen control has the long exclusion at both pairs
of inputs and occurs in none of the other factor's direct angles.
Expand the chosen factor and integrate in a nonzero component.
The denominator is at least $2\pi\la^r$ even when the chosen factor
is earlier. The cost is at most $C N^C\la^{n-r}e^{-\gamma N}$.

Finally, if $\ell=\ell'$, distinct centers require $n>r$.
Expand both factors. Choose a control type with a nonzero component
in the later frequency and denote its integer components by $a,a'$
at the two times, so $a\ne0$. Put $k=n-r$. The derivative of the combined phase
in this control has absolute value
$2\pi\la^r|a\la^k+a'|$. Since $\la^k$ and $\la^{-k}$ are distinct
algebraic conjugates, neither is rational. Their sum is an integer,
so
\[
 (a\la^k+a')(a\la^{-k}+a')\in\Z\setminus\{0\},\qquad
 |a\la^k+a'|\ge (|a|+|a'|)^{-1}.
\]
The product of coefficients costs at most a polynomial times
$\la^n e^{-\gamma N}$ upon differentiation, with the summable
frequency weights of \eqref{eq:four}. Division now costs an extra
frequency power and the factor $\la^{n-r}$. The former is covered
by \eqref{eq:four} with $q=1$ on the two factors. The latter is at
most $e^{\gamma N/2}$ by \eqref{eq:small}. This proves \eqref{eq:two}.
The two estimates \eqref{eq:single} and \eqref{eq:two} suffice for
the heat law.

\begin{remark}
The choice $a=1$, $a'=-(\la^k+\la^{-k})$ leaves the factor
$-\la^{-k}$, so a frequency gap of order $\la^n$ would be unjustified.
Equivalently, on a common interval $n_0\le r<n<n_0+H$ the numerator
in the last integration by parts can first be bounded, apart from
frequency weights, by
\[
 C N^C\la^{n_0}\bigl[\la^H(L/\la)^{D_N}\bigr].
\]
For $H=\lfloor\sqrt N\rfloor$ the bracket is smaller than every
inverse power of $N$. Once this estimate has been made at the scale
$\la^{n_0}$, division by $\la^r/(|a|+|a'|)$ costs only the frequency
weight. The growth across the interval was already included in the
bracket. In the longer window of \eqref{eq:small} we kept the
corresponding growth factor $\la^{n-r}$ explicitly.
\end{remark}

\section{Quadratic comparison estimates}\label{sec:energy}

For both geometries, dropping the superscript $n$ inside a step,
the exact update is
\begin{equation}\label{eq:step}
 A_{n+1}-A_n=\frac1{N^3}\sum_i\chi_i
       \left[-P_i(d_i-u_i)+\tfrac12(d_i-u_i)^2\right].
\end{equation}
Set $D_i=H_i-G_i$ and define the local function at step $n$ by
\begin{equation}\label{eq:C0}
 \mathcal C_i^n=\widehat B_i^n-v_i^n H_i^n-(x_i^n-v_i^n)G_i^n .
\end{equation}
The expected angular
errors in \eqref{eq:step} vanish on the line by \eqref{eq:mart}
and are exponentially small on the ring by \eqref{eq:single}.
The remaining linear term is $-P_i(D_i-D_{i+1})+P_i r_i$.
The sign of the weight term follows from summation by parts.
\begin{equation}\label{eq:parts}
 \sum_i\chi_i P_i(D_i-D_{i+1})
 =\sum_i\chi_i(x_i-v_i-m_N)D_i+
   \sum_i(\chi_i-\chi_{i-1})P_{i-1}D_i .
\end{equation}
Combined with $-\ang_i(d_i^2)/2$ in the dissipation, the first
term gives \eqref{eq:C0} up to the $m_N$ term and the difference
of squares in \eqref{eq:B}.

\subsection{The ring}
On the ring the last sum in \eqref{eq:parts} vanishes and the
difference of squares sums to zero. We need to bound the pairing
of $P_i^n$ with the discretization error in \eqref{eq:u}.
In all time sums over steps up to $S$ we use the complete steps
$n=0,\ldots,K_S-1$.

\paragraph{The spatial mean on the ring.}
Write $\bar P^n=N^{-1}\sum_i P_i^n$ and $r_i^n=u_i^n-(G_i^n-G_{i+1}^n)$.
One must retain the constant mode in pairing $P^n$ with $r^n$.
A sampled derivative need not sum to zero.
For $f(t,X)=\partial_X G(v(t,X))$ the periodic trapezoidal rule gives
\[
 \left|N^{-1}\sum_i f(t,X_i)\right|
 \le \frac{\|\partial_X^2 f(t,\cdot)\|_\infty}{12 N^2}.
\]
Indeed, the integral is zero and linear interpolation on the mesh
has integrated error at most the right hand side. The bound is uniform
on $[0,S]$ by smoothness in the positive temperature range.
Since $u_i^n=-N\int_{t_n}^{t_{n+1}} f(t,X_i)\,dt$ and the discrete
gradient telescopes, $\left|\sum_i r_i^n\right|\le C_S N^{-2}$.
On $\sum_i x_i^n\le C_0N$, the spatial difference equation gives
$\max_i|P_i^n-\bar P^n|\le C N$ by summing absolute increments once
around the ring. The initial anchor therefore gives $|\bar P^0|\le CN$.
A transfer is bounded in magnitude by the total energy of its two
incident sites, so $N^{-1}\sum_i|d_i^n|\le 2C_0$. The update for $P$
gives $|\bar P^{n+1}-\bar P^n|\le 2C_0+C_S/N$ and hence
$\sup_{n\le K_S}|\bar P^n|\le C_S N^2$.
Using $\max_i |r_i^n|\le C_S N^{-2}$, we obtain
\[
 \frac1{N^3}\sum_{n<K_S}\left|\sum_i P_i^n r_i^n\right|
 \le \frac1{N^3}\sum_{n<K_S}
 \left(C N\sum_i |r_i^n|+|\bar P^n|\left|\sum_i r_i^n\right|\right)
 \le \frac{C_S}{N}.
\]
This controls both modes without changing the time update or anchoring
the primitive again.

The remaining $m_N$ contribution after summation and normalization
is at most $C_S\E|m_N|$ because $\sum_i |D_i|\le C N$ on the cap.
The terms $u_i d_i$ and $u_i^2$ cost $O_S(N^{-1})$ in total by
\eqref{eq:conserve} and \eqref{eq:u}. The number of applications
of \eqref{eq:single} is polynomial. Summing \eqref{eq:step} therefore
gives
\begin{equation}\label{eq:ring}
 \E A_{K_S}+\frac1{N^3}\sum_{n<K_S}\sum_i
              \E \mathcal C_i^n=o(1).
\end{equation}
By \eqref{eq:coercive}, $\mathcal C_i^n\ge c_2 (x_i^n)^2-C_2$ for some $c_2>0$.
Thus the space--time average of $\E x_i^2$ is bounded uniformly.

\subsection{The line}
Write $b^\chi=(\log\chi)'$, fix $\alpha_0>0$ to be chosen below,
and put $w(t)=e^{-\alpha_0 t}$, $w_n=w(t_n)$ and
$\alpha_N=N^2(e^{\alpha_0/N^2}-1)$. Set
\begin{equation}\label{eq:CL}
 C_i^{\rm line}= \mathcal C_i^n+b^\chi(X_i)p_i(H_i-G_i)+\alpha_N p_i^2/2.
\end{equation}
Multiplying \eqref{eq:step} by $w_{n+1}$ and using
$w_n-w_{n+1}=w_{n+1}\alpha_N/N^2$ yields for $k\le K_S$
\begin{align}
 w_k\E A_k+
 \sum_{n<k}\frac{w_{n+1}}{N^2}\E\langle C^{\rm line}\rangle_n
 &=\E A_0+\mathrm{Err}_k,\label{eq:line}\\
 |\mathrm{Err}_k|&\le
 \frac{C_S}{N}\sum_{n<k}\frac{w_{n+1}}{N^2}
       \E\langle 1+p^2+x^2\rangle_n .\label{eq:err}
\end{align}
Here $\langle\cdot\rangle_n$ evaluates all entries at step $n$.
Indeed $(\chi_i-\chi_{i-1})/\chi_i=b^\chi(X_i)/N+O(N^{-2})$
uniformly, since $|\chi'|+|\chi''|\le C\chi$.
Replacing $P_{i-1}$ by $P_i$ in the second sum of \eqref{eq:parts}
costs at most $C\chi_i(1+x_i^2)/N$ per summand.
The Taylor remainder costs $C\chi_i(1+p_i^2+x_i^2)/N$.
The bound $|P_i r_i|\le C_S|p_i|/N$ handles the primitive error,
and $|u_i d_i|+u_i^2\le C_S(1+x_i+x_{i+1})/N$ handles the square.
Finally $\sum_i\chi_i(x_{i+1}^2-x_i^2)=
\sum_i(\chi_{i-1}-\chi_i)x_i^2$ has the same relative weight error.
All sums are legitimate by the preparation in Section~\ref{sec:prep}.

Use $|D_i|\le C(1+x_i)$ and Young's inequality in \eqref{eq:CL}.
Taking $\alpha_0$ sufficiently large gives
\begin{equation}\label{eq:coerline}
 C_i^{\rm line}\ge c_3(x_i^2+p_i^2)-C_3,\qquad c_3>0 .
\end{equation}
We may enlarge $\alpha_0$ further below. For large $N$ absorb
\eqref{eq:err} using \eqref{eq:coerline}, since the total mass of
the weights is bounded. This gives
\[
 \sup_{k\le K_S}\E A_k+
 \frac1{N^2}\sum_{n<K_S}\E\langle x^2+p^2\rangle_n\le C_S,
 \qquad \sup_{k\le K_S}|\mathrm{Err}_k|=o(1).
\]

\section{Identification of the local law}\label{sec:local}

\subsection{Compactness, invariance and entropy}
Introduce the finite measures on macroscopic variables and infinite
rooted configurations obtained by taking expectation of
\begin{equation}\label{eq:root}
 \frac1{N^3}\sum_{n<K_S,i} w_{n+1}\chi_i
  \delta_{(t_n,X_i,p_i^n,\theta_i(b^n,z^n))}.
\end{equation}
On the ring omit $p_i^n$ altogether, set $w=\chi=1$, and use the
periodic extension only for reading fixed windows.
The macroscopic marginal converges to $w(t)\chi(X)\dd t\dd X$.
The bounds in Section~\ref{sec:energy} give tightness of every
physical coordinate, since the weights at a fixed lattice offset
have bounded ratio. The line also has a bound on the integrated
second moment of $p_i^n$. Together with compactness of each control
torus and integrability of the spatial weight this gives tightness
on the product space by taking compact sets with summable error
probabilities for the countably many coordinates. Pass to a weak limit and
disintegrate over the macroscopic variables, including the primitive
coordinate $P_i^n/N$ on the line, denoted by $y$ in the limit.

Almost every conditional configuration law is invariant under both
translation and $F$. Indeed, test with a bounded Lipschitz function
of the macroscopic variables times a bounded continuous cylinder
function of the configuration. Shifting the sum by one site changes
$X_i$ by $1/N$ and by \eqref{eq:P} changes the primitive coordinate
on the line by at most $(x_{i+1}+C)/N$. Shifting by one step changes
it by at most $(x_i+x_{i+1}+C)/N$. Both differences tend to zero
in integrated first moment by the bounds already proved. Neighboring
weight ratios tend uniformly to one and the time endpoints have
mass $O_S(N^{-2})$. Applying a local map to a periodic lift gives the
same fixed-window readings as evolving the ring. Passage to the limit
and a countable determining family establish the two invariances.

We give the entropy detail because the primitive coordinate can
depend on the entire past of a cut. Normalize \eqref{eq:root} to a
probability for fixed $S>0$. At each step, for a block of $l$ sites
and each residue class of the starting site modulo $l$ on the line,
the blocks are disjoint. Superadditivity of relative entropy bounds
the sum of their entropies relative to the product reference by $CN$,
also for infinite collections by finite exhaustion. On the ring
divide into $\lfloor N/l\rfloor$ disjoint blocks starting at a chosen
origin and average over all $N$ origins. Each starting site then
occurs $\lfloor N/l\rfloor$ times, so the sum over all starts is
at most $CN^2/\lfloor N/l\rfloor\le 2CNl$ for $N\ge2l$.
Thus the mean block entropy for the random root is bounded by
$C_S l$, using $\chi_i\le1$ and the normalization of the weights.

Let a mark take $M_0$ values according to a finite partition of the
macroscopic variables and $y$ when present. Conditional on a choice of
$(n,i)$ the additional mean block entropy from conditioning on the
mark is mutual information, bounded by $\log M_0$. Removing the choice
of $(n,i)$ by convexity shows that
\[
 \sum_A \pr(A)D(\mu_{A,[1,l]}\Vert\pi_{[1,l]})
                \le C_S l+\log M_0
\]
for the conditional block laws in the limit, by taking continuity
sets for the partition and applying lower semicontinuity. Each conditional law
$\mu_A$ is invariant under translations and $F$. Divide by $l$ and
let $l\to\infty$. The mean entropy density bound is independent of the
partition. Along a refining sequence of such partitions generating the
conditioning sigma field, conditional laws converge weakly almost
surely by martingale convergence on a countable convergence-determining
family. Lower semicontinuity of $\mathfrak h$ and Fatou's lemma now
give finite entropy density for almost every conditional law.

Before conditioning on the macroscopic variables, the limiting
control marginal is product Haar. At each step this follows from
the autonomous update of $b$ and the initial conditioning on $z^0$
alone, with any fixed control window eventually shorter than the ring.
The conditional control marginals are translation invariant. The
product Haar law is extreme among translation-invariant laws by
ergodicity, hence each such marginal is the same almost everywhere.
For instance averaging the marginals on a conditioning event and on
its complement gives a two-term convex decomposition, and a countable
family of tests suffices. Proposition~\ref{prop:stat} identifies the
conditional configuration laws as
\begin{equation}\label{eq:mix}
 \int_{(0,\infty)}\pi_{a/2}\,\omega_{t,X,y}(\dd a)
\end{equation}
with $y$ suppressed on the ring. This argument did not condition
the angular estimates on an event depending on future currents.

\subsection{Selection of the temperature and second moments}
On the ring the limiting Gibbs expectation of \eqref{eq:C0} at
mean energy $a$ is, by \eqref{eq:equil},
\begin{equation}\label{eq:positive}
 aG(a)-vG(a)-(a-v)G(v)=(a-v)(G(a)-G(v))
                  \ge \frac{\sigma}{2}(a-v)^2 .
\end{equation}
On the line the corresponding conditional expectation of
\eqref{eq:CL} is
\begin{equation}\label{eq:positiveline}
 \bigl[a-v+b^\chi(X)y\bigr]\bigl[G(a)-G(v)\bigr]
                       +\frac{\alpha_0}{2}y^2 .
\end{equation}
Since $|b^\chi|\le1$ and $|G(a)-G(v)|\le |a-v|/2$, the cross term
is bounded in absolute value by
$\sigma(a-v)^2/4+y^2/(4\sigma)$. Choose $\alpha_0$ satisfying
\eqref{eq:coerline} and $\alpha_0>1/(2\sigma)$.
Then \eqref{eq:positiveline} bounds a positive constant times
$(a-v)^2+y^2$ from below.

Here is the direction of the limit argument. Let $C$ denote the
applicable limiting local function, before taking its Gibbs expectation,
with the continuum value $v(t,X)$ and, on the line, $\alpha_0$.
Replacing the discrete parameters in the integrals costs $o(1)$
because $|v_i^n-v(t_n,X_i)|=O(1/N)$,
$\alpha_N-\alpha_0=O(N^{-2})$ and the integrated second moments are
bounded. For a fixed constant $C_*$ large enough, $C+C_*$ is
nonnegative and continuous and dominates a positive multiple of
$x_0^2$ and also $y^2$ on the line. Use its bounded truncations and
take a lower limit, then subtract the constant times the limiting mass.
The limiting integral of $C$ is at most the lower limit of the
discrete integrals. The latter have upper limit at most zero by
\eqref{eq:ring} or \eqref{eq:line} with $k=K_S$ and $A_k\ge0$.
By \eqref{eq:mix}--\eqref{eq:positiveline} the limiting integral is
nonnegative. Consequently all inequalities are equalities,
$a=v(t,X)$ almost surely in the mixture and $y=0$ on the line.
In particular
\begin{equation}\label{eq:end}
                    \E A_{\lfloor SN^2\rfloor}\longrightarrow0
\end{equation}
for every fixed $S$. The initial conditioning was chosen independently
of the time horizon, so the same holds on any finite time grid.

The integrals of $C+C_*$ converge to its limiting integral. Subtract
the integrals of $\min(C+C_*,D)$ and let $D\to\infty$ to obtain
uniform integrability along the sequence (use
$z\one_{\{z>2D\}}\le2(z-D)_+$ for $z\ge0$). By coercivity, and since
$w_{n+1}$ is bounded below on the time window,
\begin{equation}\label{eq:tail}
 \lim_{D\to\infty}\limsup_N \frac1{N^2}\sum_{n<K_S}
  \E\left\langle (x^n)^2\one_{\{x^n>D\}}\right\rangle=0,\qquad
 \frac1{N^2}\sum_{n<K_S}\E\langle(p^n)^2\rangle\to0
       \quad\text{on the line}.
\end{equation}
The first assertion holds in both geometries. The same argument
on every subsequence gives convergence of the full sequence. It is
important here that the square of the transfer was combined with
the drift before passing to the limit.

\subsection{Convergence in probability of local tests}
Identification so far gives \eqref{eq:local} in expectation by
dividing by the positive smooth weights on compact sets. If convergence
in probability fails for a real test, pass to a subsequence on which
one signed deviation by some fixed amount has probability at least
$\delta>0$. Take rooted measures conditioned on those events.
They are dominated by $\delta^{-1}$ times the unconditioned measures
and thus have subsequential limits with the same domination.
Their $(t,X)$ marginal is unchanged because the choice of root uses
deterministic weights. Translation invariance of the conditional
configuration laws still follows by shifting the sum, since the
conditioning event is fixed for the entire trajectory. At almost
every $(t,X)$ the conditional limit is therefore a translation-invariant
probability absolutely continuous with respect to the product
$\pi_{T(t,X)}$. Its density is translation invariant and hence constant
by ergodicity. The expectation under the conditioning must approach
the same limit, contradicting the signed deviation. Real and imaginary
parts give the general case.

\section{Uniformity in time and in the cut}\label{sec:paths}

For a fixed smooth macroscopic test $\psi$, compactly supported on the
line or periodic on the circle, define the unweighted projection
\[
 Z_n^\psi=N^{-2}\sum_i\psi(X_i)P_i^n .
\]
This sum involves $O_\psi(N)$ cuts. We prove
$\max_{n\le K_S}|Z_n^\psi|\to0$ in probability. In its update the
drift is
\[
 N^{-2}\sum_i\psi(X_i)\bigl[-H_i^n+H_{i+1}^n+u_i^n\bigr]
\]
and the remainder is $-N^{-2}\sum_i\psi(X_i)\eta_i^n$.

\subsection{Line}
On any interval of at most $\delta N^2$ steps, spatial summation by
parts and Cauchy--Schwarz bound the total drift by
\[
 C_{\psi,S}\left(\delta+\sqrt\delta
  \left[N^{-3}\sum_{n<K_S}\sum_{i\in I_N}(x_i^n)^2\right]^{1/2}\right),
\]
where $I_N$ is the lattice support of $\psi$ enlarged by one site on
each side. Indeed the differences of $\psi$ cost $C_\psi/N$ and
$H_i^n\le x_i^n$. The bracket has bounded expectation since $\chi$
is bounded below there. This yields a modulus of continuity in
probability for the drift.

For each cut split the martingale differences \eqref{eq:mart} according
as $x_i^n+x_{i+1}^n\le D$ or $>D$. The indicators are known before
the two new labels at this cut are revealed. Denote the large part
by $\eta_i^{n,>}$. The expectation of the maximum absolute projected
partial sum of this part is bounded by
\begin{align*}
 &\frac{2}{N^2}\sum_{i\in I_N}|\psi(X_i)|
           \left(\sum_{n<K_S}\E|\eta_i^{n,>}|^2\right)^{1/2}\\
 &\hspace{1cm}\le C_\psi\left[
 N^{-3}\sum_{n<K_S}\sum_{i\in I_N}
 \E\left((x_i^n+x_{i+1}^n)^2\one_{\{x_i^n+x_{i+1}^n>D\}}\right)
 \right]^{1/2}.
\end{align*}
The first bound uses Doob's $L^2$ inequality at each cut and the
triangle inequality. The second follows from Cauchy--Schwarz over
the $O_\psi(N)$ cuts and $|\eta_i^n|\le2(x_i^n+x_{i+1}^n)$. The right side tends to zero with $N$ first
and then $D$ by \eqref{eq:tail}, since the larger site exceeds $D/2$.
For the bounded part the martingale sum over any $h$ consecutive steps
has $L^q$ norm at most $C_{q,D}\sqrt h$ for every fixed $q>2$.
Indeed a centered conditional increment bounded by $B$ has conditional
exponential moment at parameter $t$ at most
$\cosh(tB)\le e^{t^2B^2/2}$ by convexity. Iteration and integration
of the Gaussian tail give the estimate. Summing the cut norms bounds
the projected increment by $C_{\psi,q,D}\sqrt h/N$ in $L^q$.
Linear interpolation preserves the $|t-s|^{1/2}$ bound in norm,
using linearity within a mesh cell and splitting at mesh endpoints.
The continuity criterion with $q>2$ gives tightness. Together with the
large-part bound this gives tightness of the projected paths, including
the initial values controlled by $A_0$.

By Cauchy--Schwarz, $|Z_n^\psi|^2\le C_\psi A_n$. The integrated
square tends to zero in probability by \eqref{eq:tail} and
\eqref{eq:end}, including for the interpolated paths.
A continuous subsequential limit with zero time integral of its square
vanishes identically. This proves the assertion on the line.

\subsection{Ring}
The total drift over $h$ steps is at most $C_{\psi,S}h/N^2$ by
the energy cap and summation by parts. For the angular part use
\eqref{eq:center} with $f_{ni}=\psi(X_i)$.
For any interval $I$ of steps, \eqref{eq:two} gives
\[
 \E\left|\sum_{n\in I,i}\psi(X_i)\eta_i^n\right|^2
 \le C_\psi\sum_{n\in I,i}\E (x_i^n)^2+C_\psi N^C e^{-a_0N}.
\]
Indeed each diagonal center square is bounded by
$C_\psi(x_i^2+x_{i+1}^2)$, and the number of pairs is polynomial.
Pad the sequence by zeros up to the next power of two. A prefix
is a disjoint union of at most one dyadic interval of each size.
Cauchy--Schwarz bounds the square of the largest prefix sum by the
number of levels times the sum of squares over all intervals on all
levels. At each level the intervals partition the padded window, so
\[
 \E\max_{k\le K_S}
 \left|N^{-2}\sum_{n<k,i}\psi(X_i)\eta_i^n\right|^2
 \le \frac{C_{\psi,S}(1+\log N)^2}{N^4}
        \sum_{n<K_S,i}\E(x_i^n)^2+C_{\psi,S}N^C e^{-a_0N}=o(1).
\]
The last step uses the bounded space--time second moment from
\eqref{eq:ring}. At a fixed finite grid of macroscopic times
\eqref{eq:end} makes the projections tend to zero. Refine that grid
using the drift modulus and the maximal estimate to obtain uniform
convergence. This argument also applies to $\psi=1$.

\subsection{Removing spatial smoothing}
In both settings \eqref{eq:P} implies for $j\ge i$ that
\[
 p_j^n-p_i^n\ge -C(j-i)/N ,
\]
with lifts on the circle, since $x_i^n\ge0$ and $m_N$ is bounded on
the cap. If $p_i^n>\varepsilon$, a right interval of macroscopic
length $\min(\varepsilon/(2C),1/4)$ has $p_j^n\ge\varepsilon/2$.
If $p_i^n<-\varepsilon$, use the interval on the left with the
opposite sign. On an enlarged compact set choose finitely many
nonnegative smooth bumps with positive integrals, at least one
supported inside each possible such interval, by using a fine fixed
grid. The associated projection would have absolute value bounded
away from zero for large $N$. The preceding uniform convergence for
this finite family proves
\begin{equation}\label{eq:maxP}
 \max_{n\le K_S,\, X_i\in I}|P_i^n|/N\longrightarrow0
               \quad\text{in probability}
\end{equation}
for every compact $I$ or the whole circle.

Summing the spatial equation of \eqref{eq:P} and using
\eqref{eq:cells} gives \eqref{eq:density}, the extra ring term being
$(k-i)m_N/N$. Summing the time equation gives
\[
 \frac1N\sum_{r<n}d_i^r-\int_0^{t_n}j(t,X_i)\dd t
                       =(P_i^0-P_i^n)/N ,
\]
proving \eqref{eq:current}. Also \eqref{eq:P} and \eqref{eq:maxP}
give $\max x_i^n/N\to0$ in probability on the same compact windows.
Thus changing an endpoint to a position in a suspension collar costs
$o_{\pr}(1)$ for either normalized quantity, since only the boundary
bonds contribute to the energy change of an interval and each cut
current changes by at most a bounded number of single transfers. One can use
a slightly longer window at the final endpoint. The statement about
local tests \eqref{eq:local} uses the section coordinates.

Finally each conditioning event in Section~\ref{sec:prep} has probability
tending to one. Removing it preserves all convergence-in-probability
statements. No assertion of an unconditional second moment bound is
needed for initial data with heavy tails. This completes the proof of
Theorem~\ref{thm:main}. \hfill$\square$

\section*{Author contributions and AI disclosure}
Zhonghan Wang conceived and led the research, defined the objectives and verification standards, and takes full responsibility for the manuscript. AI assistance (OpenAI Codex) was used for mathematical derivation, literature checking, numerical and symbolic calculations, drafting, and internal verification. Independent cross-model verification and prior-art checking were conducted using Google Gemini.


\clearpage
\begin{thebibliography}{9}
\bibitem{CLO}
G. Canestrari, C. Liverani and S. Olla.
\emph{Heat equation from a deterministic dynamics}.
Invent. Math. \textbf{245} (2026), 1437--1504.
\href{https://doi.org/10.1007/s00222-026-01429-1}{doi:10.1007/s00222-026-01429-1}.

\bibitem{Chen}
B. Chen.
\emph{Microscopic derivation of Fourier's law and absolutely convergent
Green--Kubo conductivity for a nonlinear autonomous Hamiltonian collision chain}.
Physics Commons, \href{https://openrsi.foundation/openrsi-physics/commons/r/PCR-10788/}{result PCR-10788}
on \href{https://openrsi.foundation/openrsi-physics/commons/p/PC-001134/}{problem PC-1134},
27 December 2026.

\bibitem{KMP}
C. Kipnis, C. Marchioro and E. Presutti.
\emph{Heat flow in an exactly solvable model}.
J. Stat. Phys. \textbf{27} (1982), 65--74.
\href{https://doi.org/10.1007/BF01011740}{doi:10.1007/BF01011740}.

\bibitem{LSU}
O. A. Ladyzhenskaya, V. A. Solonnikov and N. N. Ural'tseva.
\emph{Linear and Quasi-linear Equations of Parabolic Type}.
Translations of Mathematical Monographs, vol.~23.
American Mathematical Society, Providence, RI, 1968.
\href{https://doi.org/10.1090/mmono/023}{doi:10.1090/mmono/023}.

\bibitem{Misaki}
K. Misaki.
\emph{Normal Fourier Conduction in One- and Two-Dimensional Autonomous
Canonical Lattices}.
Hexagon preprint \href{https://hexagonmath.org/2612.09599v1}{hexagon:2612.09599v1},
27 December 2026.

\bibitem{Seeley}
R. T. Seeley.
\emph{Extension of $C^\infty$ functions defined in a half space}.
Proc. Amer. Math. Soc. \textbf{15} (1964), 625--626.
\href{https://doi.org/10.1090/S0002-9939-1964-0165392-8}{doi:10.1090/S0002-9939-1964-0165392-8}.
\end{thebibliography}
\end{document}